\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{enumitem,booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,fit}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newif\ifanonymous
\anonymousfalse

\hypersetup{pdftitle={Witness Isolation with Inverse-Polylogarithmic Success Implies NP in P/poly},pdfauthor={Sebastian Ben Daniel}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Ppoly}{\mathsf P/\mathsf{poly}}
\newcommand{\I}{\mathcal I}
\newcommand{\E}{\mathbb E}
\newcommand{\CS}{\mathcal S}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\setlist[itemize]{label=$\bullet$}
\numberwithin{equation}{section}

\title{Witness Isolation with Inverse-Polylogarithmic Success\\
Implies $\NP\subseteq\Ppoly$\\[6pt]
\large A Self-Improving Minimax Transfer}
\ifanonymous
\author{}
\date{}
\else
\author{Sebastian Ben Daniel\\
\small Ben-Gurion University of the Negev\\
\small\texttt{sebastia@post.bgu.ac.il}}
\date{}
\fi

\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
The Valiant--Vazirani isolation lemma prunes the solution set of a
satisfiable circuit on $n$ variables down to a single solution with
probability $\Omega(1/n)$, without looking at the circuit. Dell, Kabanets,
van Melkebeek, and Watanabe showed that nonuniform pruning with success
probability above $2/3$ exists if and only if $\NP\subseteq\Ppoly$, and that
black-box procedures cannot beat $O(1/n)$. They left open the range between
$\omega(1/n)$ and $2/3$ for procedures that read the circuit.

We show that for such procedures any substantial improvement on
Valiant--Vazirani yields small circuits for SAT. For any fixed $a,C>0$, a nonuniform
polynomial-size pruning procedure with success probability
$2^{-C(\log\log n)^a}$, and in particular any inverse-polylogarithmic
success probability, exists if and only if $\NP\subseteq\Ppoly$. The
hypothesis is weak: success is required only on circuits whose solution
sets are affine subspaces, given without a basis, and it is measured in the
number of variables at every description length, as in the
Valiant--Vazirani guarantee itself. Outputs may be arbitrary circuits, and
no cryptographic assumption is used. Earlier collapses needed constant
success, success of order $1/\log L$ in the description length $L$, or
outputs given as explicit affine equations.

For unrestricted inputs, every improvement on Valiant--Vazirani by a
growing factor has a consequence: success $g(n)/n$ with $g\to\infty$ gives
circuits of size $\poly(s)\,2^{O(n/g(n))}$ deciding satisfiability of
size-$s$ circuits with $n$ inputs. On inputs with exactly two solutions the
threshold is sharp: success $1/2+n^{-c}$ implies $\NP\subseteq\Ppoly$,
while one random affine equation achieves exactly $1/2$. Below
inverse-polylogarithmic success on affine inputs we obtain graded bounds,
down to SAT circuits of size $2^{n^{o(1)}}$ for polynomial-length
descriptions from any success $\omega(n^{-1/2})$.

The main proof makes a minimax transfer self-improving. The distinguisher
must decide whether the isolator keeps exactly one point of a private
region of $2^t$ points. We compile that test into satisfiability on $t$
variables, which turns the transfer into a recurrence in witness length.
The smaller SAT circuits are hardwired into the distinguisher and never fed
to the isolator, so descriptions grow only polynomially per step, and two
steps give polynomial size.
\end{abstract}

\thispagestyle{empty}
\newpage
\pagenumbering{arabic}

\section{Introduction}

The isolation lemma of Valiant and Vazirani~\cite{VV} is a randomized
reduction that takes a Boolean circuit $H$ on $n$ variables and returns a
circuit on the same variables whose solutions are a subset of $\Sol(H)$.
If $H$ is satisfiable, the output has exactly one solution with probability
$\Omega(1/n)$. The construction intersects $\Sol(H)$ with a random affine
subspace and never looks at $H$, and the $1/n$ loss is the cost of guessing
the scale $|\Sol(H)|$.

The lemma is one of the basic tools of complexity theory. It shows that
satisfiability with the promise of at most one solution is as hard as
satisfiability under randomized reductions, it is the first step of
Toda's theorem that the polynomial hierarchy reduces to counting~\cite{Toda},
and an isolation lemma for $k$-CNFs is how Calabro, Impagliazzo, Kabanets,
and Paturi showed that Unique $k$-SAT is essentially as hard as
$k$-SAT~\cite{CIKP}. In each of these uses the success probability is a
cost that compounds. Recent work turning Toda's reduction into a solver
identifies the Valiant--Vazirani factor as one of its main
expenses~\cite{FY25}.

Can the $1/n$ be improved? Dell, Kabanets, van Melkebeek, and
Watanabe~\cite{DKMW} showed that a nonuniform randomized polynomial-time
pruning procedure with success probability above $2/3$ exists if and only
if $\NP\subseteq\Ppoly$, and that in a black-box setting, which includes
the Valiant--Vazirani construction, success $O(1/n)$ is optimal. The
reverse direction of the first result is the easy one: with
polynomial-size SAT circuits, search-to-decision finds a witness, and its
point predicate isolates deterministically. For procedures that read the
circuit they left the middle open, calling it ``an interesting open problem
to consider intermediate values of $p$, namely $\omega(1/n)<p\le2/3$.'' Success cannot simply be
amplified by repetition: the procedure must output one circuit, and picking
a uniquely satisfiable one among several runs would require deciding
uniqueness.

\paragraph{Our answer.}
For procedures that may read the whole circuit and output any circuit,
improving on Valiant--Vazirani gives small circuits for SAT.
\begin{itemize}[nosep,leftmargin=1.5em]
\item On inputs whose solution sets are affine subspaces, success
 $2^{-C(\log\log n)^a}$, and in particular any inverse-polylogarithmic
 success, is equivalent to $\NP\subseteq\Ppoly$ (Theorem~\ref{thm:main}).
\item On all inputs, any improvement by a growing factor, that is, success
 $g(n)/n$ with $g\to\infty$, gives circuits of size
 $\poly(s)\,2^{O(v/g(v))}$ for satisfiability of size-$s$ circuits with
 $v$ inputs (Theorem~\ref{thm:general}).\footnote{The exponent counts
 inputs, not gates, so a subexponential $k$-SAT algorithm, such as the one
 in~\cite{OAI26}, now given an elementary proof by Mazor and
 Pass~\cite{MP26}, does not give it: the Tseitin encoding adds a variable per gate.}
\item On inputs with exactly two solutions the threshold is sharp: one
 random affine equation succeeds with probability exactly $1/2$, and
 $1/2+n^{-c}$ is equivalent to $\NP\subseteq\Ppoly$
 (Theorem~\ref{thm:twopoint}).
\end{itemize}
Below inverse-polylogarithmic success on affine inputs we still obtain
graded bounds, from size $n^{(\log\log n)^{O(1)}}$ down to $2^{n^{o(1)}}$
for polynomial-length descriptions at success $\omega(n^{-1/2})$ (Theorem~\ref{thm:graded}).

\paragraph{How this paper came about.}
This paper completes a line of preprints on the intermediate range, none of
which has been submitted for publication. The first~\cite{BD26c} showed, assuming indistinguishability obfuscation,
that success $a/\log L$ in the description length $L$ implies
$\NP\subseteq\Ppoly$, and with one-way functions also that it is
impossible; it plants a known affine subspace inside a larger solution set. Its analysis also showed why tests on the planted region stop
at the logarithmic scale. The second~\cite{BD26} removed the cryptography:
success $\epsilon$ on affine inputs with at most $2^{\floor{2/\epsilon}}$
solutions implies $\NP\subseteq\Ppoly$, as does success $10/\log L$ on
affine inputs with at most $L^{1/3}$ solutions, and the threshold for one-
or two-solution inputs drops to $3/5$. Its regional counting cannot go
below order $1/\log L$. The third~\cite{BD26b} went much further in a
restricted model where the output must be the input conjoined with
explicit affine equations (Section~\ref{sec:related}).

All three stop at the logarithmic scale, or need explicit outputs, for the
same reason. The proof must test whether the isolator keeps exactly one
point of a private region, and with arbitrary outputs that region test
costs $2^t$ for a region of $2^t$ points. The new idea here is to pay for
it with satisfiability on $t$ variables instead, using smaller SAT circuits
that are hardwired into the distinguisher and never shown to the isolator.
This turns a single transfer into a recurrence in witness length, and two
steps of it reach polynomial size. The one-step argument also gives, without cryptography,
the collapse from $c/\log L$ for every $c>0$ that~\cite{BD26c} derived
from obfuscation (Remark~\ref{rem:base}).

\subsection{Results}

A \emph{pruning transformation} $\I$ is a randomized, possibly nonuniform
family of polynomial-size circuits. On a circuit description $H$ of length
$L$ with $n$ declared variables, it returns a circuit on the same variables
with $\Sol(\I(H;\rho))\subseteq\Sol(H)$ for every random tape $\rho$. The
output may be any circuit. Its size, advice, and randomness are polynomial
in $L$. It has \emph{witness-length guarantee} $p$ if, for all
sufficiently large $n$ and every $n$-variable input $H$ whose solution set
is a nonempty affine subspace of $\F_2^n$, it outputs a uniquely
satisfiable circuit with probability at least $p(n)$, whatever the
description length of $H$. Definition~\ref{def:guarantee} gives the formal
version. The Valiant--Vazirani procedure has witness-length guarantee
$\Omega(1/n)$ on all inputs. Restricting attention to affine inputs, given
without a basis, only weakens the hypothesis.

\begin{theorem}[Main theorem]\label{thm:main}
Fix $a,C>0$. The following are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item Some pruning transformation has witness-length guarantee
 $p(n)\ge2^{-C(\log\log(n+4))^a}$.
\item $\NP\subseteq\Ppoly$.
\end{enumerate}
\end{theorem}

Since $c/(\log(n+2))^a\ge2^{-(a+1)\log\log(n+4)}$ for all large $n$,
the case $a=1$ already covers inverse-polylogarithmic success.

\begin{corollary}\label{cor:polylog}
For any fixed $a,c>0$, a pruning transformation with witness-length
guarantee $c/(\log(n+2))^a$ exists if and only if $\NP\subseteq\Ppoly$.
\end{corollary}

With $q+1$ steps instead of two, success $c/R_q(n)^a$ suffices, where
$R_q^{\circ q}=\log$ is a fractional iterate of the logarithm; for $q\ge2$
this requires a strictly weaker guarantee than Theorem~\ref{thm:main} (Theorem~\ref{thm:fractional}).

Write $\CS(s,v)$ for the size of the smallest circuit that decides
satisfiability of circuit descriptions of length at most $s$ with at most
$v$ variables (Section~\ref{sec:prelim}).

\paragraph{Unrestricted inputs: every improvement on Valiant--Vazirani
counts.}
The question of Dell et al.\ concerns isolators for all satisfiable
circuits. If the guarantee holds for every satisfiable input rather than
only affine ones, a short argument covers the whole range above $1/n$. Say
that $\I$ has \emph{general witness-length guarantee} $p$ if
\eqref{eq:universal} holds for every satisfiable $n$-variable input, and
write $H_M=\sum_{k=1}^M1/k$.

\begin{theorem}[General inputs]\label{thm:general}
Let $\I$ have general witness-length guarantee $p$. There is a constant
$D$, depending only on $\I$ and the encoding, such that for all large $v$,
all $M\ge2$ and $0<\Delta\le1$ with $p(v)\ge1/H_M+\Delta$, and all $s\ge v$,
\[
 \CS(s,v)\le(s+M+\Delta^{-1})^D.
\]
Consequently $\CS(s,v)\le(s+2)^{O(1)}2^{O(1/p(v))}$. In particular, if
$p(n)=g(n)/n$ with $g\to\infty$, then $\CS(s,v)\le(s+2)^{O(1)}2^{O(v/g(v))}$,
which is $2^{o(v)}$ for $s=\poly(v)$.
\end{theorem}

At success $c/\log n$ this gives $\NP\subseteq\Ppoly$ directly, with a pool of
polynomial size; Section~\ref{sec:overview} explains the harmonic pool.

\paragraph{Few survivors are enough.}
A pruner that leaves between $1$ and $k$ solutions with probability $p$
gives isolation with success $p/(64\log(k+1))$
(Proposition~\ref{prop:ambiguity}). So on affine inputs, constant success in
pruning to $\poly(n)$ solutions implies $\NP\subseteq\Ppoly$.

\paragraph{Two-point inputs.}
\begin{theorem}[Two-point threshold]\label{thm:twopoint}
Fix $c>0$, and let $\gamma(n)\ge(n+2)^{-c}$. Suppose a pruning
transformation outputs a uniquely satisfiable circuit with probability at
least $1/2+\gamma(n)$ on every input, of any description length, with $n$
variables and exactly two solutions, for all sufficiently large $n$. Then
$\NP\subseteq\Ppoly$. No guarantee is needed on inputs with one solution or
with more than two. Conversely, the transformation
$H\mapsto H\wedge[\langle a,x\rangle=b]$ with $a\in\F_2^n$ and $b\in\F_2$
uniform succeeds with probability exactly $1/2$ on every input with one or
two solutions.
\end{theorem}

Success above $2/3$ on all inputs gives success above $1/2$ on two-point
inputs, so Theorem~\ref{thm:twopoint} contains the forward direction of the
$2/3$ theorem of~\cite{DKMW}. It also replaces the $3/5$ of~\cite{BD26}
for one- and two-point inputs with the optimal $1/2$. The inverse-polynomial
excess cannot be replaced by an arbitrary positive excess: a variant of the
one-equation filter reaches $1/2+2^{-n-1}$ on two-point inputs
(Remark~\ref{rem:exp-excess}).

\paragraph{Graded consequences in the affine range.}
Below inverse-polylogarithmic success, the recurrence behind
Theorem~\ref{thm:main} still gives SAT circuits of nontrivial size from
affine guarantees.

\begin{theorem}[Graded consequences]\label{thm:graded}
Suppose a pruning transformation has witness-length guarantee $p$.
\begin{enumerate}[label=(\roman*)]
\item If $p(n)\ge2^{-C(\log(n+2))^\epsilon}$ for fixed $C>0$ and
 $0<\epsilon<1$, then
 $\CS(s,v)\le(s+2)^{(\log\log(v+4))^{O(1)}}$. Every language in $\NP$
 has circuits of size $m^{(\log\log m)^{O(1)}}$ at input length $m$.
\item If $p(n)\ge cn^{-\delta}$ for fixed $c>0$ and $0<\delta<1/2$, then
 $\CS(s,v)\le(s+2)^{(\log(v+2))^{O(1)}}$. Every language in $\NP$ has
 quasipolynomial-size circuits.
\item If $p(n)\ge C/\sqrt n$ for a fixed $C>2$, then there is a constant
 $\alpha<1$ such that $\CS(s,v)\le2^{O(v^\alpha(\log(v+2))^{1-\alpha})}$
 whenever $v\le s\le\poly(v)$.
\item If $p(n)=\omega(n^{-1/2})$, then
 $\CS(s,v)\le(s+2)^{v^{o(1)}}$; for $s=\poly(v)$ this is
 $2^{v^{o(1)}}$.
\end{enumerate}
\end{theorem}

Table~\ref{tab:ladder} collects these statements together with earlier
ones.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}
                >{\raggedright\arraybackslash}p{0.30\textwidth}
                >{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
\toprule
Guarantee & Model & Consequence\\
\midrule
$2/3+\Omega(1)$ & all inputs & $\NP\subseteq\Ppoly$, and conversely \cite{DKMW}\\
$1/2+n^{-c}$ & exactly two solutions &
$\NP\subseteq\Ppoly$, and conversely; $1/2$ is achievable
(Thm.~\ref{thm:twopoint})\\
constant $\epsilon>0$ & affine, $\le2^{\floor{2/\epsilon}}$ solutions &
$\NP\subseteq\Ppoly$ \cite{BD26}\\
$c/\log L$, any $c>0$ & affine & $\NP\subseteq\Ppoly$, and conversely (Rem.~\ref{rem:base}); $c=10$ with $\le L^{1/3}$ solutions in~\cite{BD26}\\
$2^{-C(\log\log n)^a}$; in particular $1/\poly(\log n)$ & affine &
$\NP\subseteq\Ppoly$, and conversely (Thm.~\ref{thm:main})\\
$c/R_q(n)^a$, $R_q^{\circ q}=\log$ & affine &
$\NP\subseteq\Ppoly$, and conversely (Thm.~\ref{thm:fractional})\\
$2^{-C(\log n)^\epsilon}$, $\epsilon<1$ & affine &
size $v^{(\log\log v)^{O(1)}}$ (Thm.~\ref{thm:graded}(i))\\
$cn^{-\delta}$, $\delta<1$ & affine, explicit affine-filter outputs &
$\NP\subseteq\Ppoly$ \cite{BD26b}\\
$cn^{-\delta}$, $\delta<1/2$ & affine &
size $2^{(\log v)^{O(1)}}$ (Thm.~\ref{thm:graded}(ii))\\
$C/\sqrt n$, $C>2$ & affine &
size $2^{v^{\alpha}}$, constant $\alpha<1$ (Thm.~\ref{thm:graded}(iii))\\
$\omega(n^{-1/2})$ & affine &
size $2^{v^{o(1)}}$ (Thm.~\ref{thm:graded}(iv))\\
$\omega(\log n/n)$ & affine, explicit affine-filter outputs &
size $2^{o(v)}$ \cite{BD26b}\\
$\omega(1/n)$ & all inputs & size $2^{o(v)}$ (Thm.~\ref{thm:general})\\
$\Omega(1/n)$ & all inputs & achieved by Valiant--Vazirani~\cite{VV}; optimal for
black-box isolation~\cite{DKMW}\\
\bottomrule
\end{tabular}
\caption{Consequences of isolation guarantees. Sizes are for SAT on $v$
variables with polynomial-length descriptions. Outputs are arbitrary
circuits except in the two rows marked otherwise. All results are
nonuniform and use no cryptographic assumption. Except for the
$c/\log L$ row, guarantees from this paper are measured in the number of
variables, uniformly over description length.}
\label{tab:ladder}
\end{table}

\paragraph{Witness length versus description length.}
The one-step results need only inputs with $L\le n^{c_0}$ and even give
$c/\log L$ for every $c>0$; the recursion behind Theorems~\ref{thm:main}
and~\ref{thm:graded} uses the uniformity in $L$ (Section~\ref{sec:scope}).

\subsection{Proof overview}\label{sec:overview}

\paragraph{The method.}
All results use one template. Suppose small circuits cannot separate
uniquely satisfiable sources from unsatisfiable ones. Minimax then gives
distributions $\mu_Y$ and $\mu_N$ on the two kinds of source that no circuit
of a given size distinguishes (Lemma~\ref{lem:minimax}). We build a parent
instance from independent sources, some \emph{active} (drawn from $\mu_Y$)
and some \emph{inactive} (drawn from $\mu_N$), with the active positions
private, and run the isolator on it. The test accepts if the output keeps
exactly one point of the private set of active witnesses; in this mixed
experiment that is exactly isolation success. Replacing the inactive
sources by satisfiable ones, one at a time, changes the acceptance only by
the indistinguishability gap, because the test never needs an inactive
witness (Lemma~\ref{lem:hybrid}). At the end all sources look alike, the
private structure is hidden from the isolator, and a combinatorial bound
caps the acceptance. If the isolator's success exceeds that bound, small
separators exist, and Valiant--Vazirani hashing turns them into SAT
circuits (Lemma~\ref{lem:VV}).

\paragraph{Pools.}
The simplest parent is a disjunction of $M$ sources on shared variables
$x\in\F_2^v$. With a harmonically sized active set, every nonempty retained
set has acceptance exactly $1/H_M$ at the reference end
(Lemma~\ref{lem:harmonic}), so success $p$ forces $M\approx e^{2/p}$ and a
separator of size $\poly(M)$; this is Theorem~\ref{thm:general}. For the
two-point theorem exactly two positions are active, so every parent that
needs a guarantee has two solutions. At the all-satisfiable end the parent
has $M$ solutions and is not affine, but no guarantee is invoked there:
whatever the output keeps, a hidden uniform pair meets it in exactly one
point with probability at most $1/2+1/(2(M-1))$.

\paragraph{Products and the recursion.}
For affine inputs, the parent is a product. Draw $t$ pairs of sources,
each a base $B_i\sim\mu_Y$ and a partner $C_i$, where the first $j$
partners are active and the rest inactive, and $j$ is uniform in
$\{0,\dots,t\}$. The parent is the conjunction of the disjunctions
$B_i\vee C_i$, with each pair sorted so that the description does not
reveal which member is the base. Its solution set is a product of one- and
two-point sets, hence affine, on $tv$ variables. At the all-satisfiable
end the base designations are fair coins the isolator cannot see, and a
flag argument bounds the averaged singleton probability by $2/(t+1)$
(Lemma~\ref{lem:flag}).

The private region now has up to $2^t$ points. Testing the singleton event
exhaustively costs $2^t$, which is polynomial only for $t=O(\log n)$ and
so stops at success of order $1/\log n$ (Remark~\ref{rem:base}). The new
step is to rename the points of the region by $t$ selector bits and decide
uniqueness with $2t+1$ nonadaptive satisfiability queries on those $t$
variables (Lemma~\ref{lem:region}). This gives the recurrence
\[
 \CS(s,v)\le(s+2)^A\bigl[1+\CS\bigl((s+2)^B,t\bigr)\bigr]
 \qquad\text{whenever } p(tv)\ge\tfrac{4}{t+1}.
\]

Two points make the recurrence usable. First, it is not circular. The
isolator still receives only the product of source pairs. The smaller SAT
circuit is hardwired into the distinguisher, where it reads the
private-region queries externally (Figure~\ref{fig:distinguisher}). So the
next query length is polynomial in the source description and independent
of the size of the smaller solver, which is why $\CS$ appears linearly on
the right. Second, descriptions grow from $s$ to $(s+2)^B$ at each step, so
$h$ steps cost a factor $(s+2)^{O(B^h)}$ (Lemma~\ref{lem:iterate}). For
Theorem~\ref{thm:main} we need only $h=2$: with
$t(v)\approx2^{K(\log\log v)^a}$, two applications bring the witness length
below $O(\log v)$, where exhaustive search is polynomial. The graded
results use longer schedules and pay for the depth. More generally, the recursion is
a way to run a minimax transfer whose distinguisher needs an $\NP$ oracle
on fewer variables: hardwiring the smaller circuit outside the procedure
under study keeps the transfer from becoming circular.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\small,
              minimum height=1.05cm,inner sep=4pt},
  hw/.style={box,dashed},
  arr/.style={-{Stealth[length=2.2mm]},thick},
  node distance=6mm and 7mm]
\node[box] (E) {inactive\\source $E$};
\node[box,right=of E] (H) {parent $H$\\length $\poly(\ell,v,t)$};
\node[box,right=of H,fill=black!8] (I) {isolator $\I$};
\node[box,right=of I] (D) {output $D$\\on $tv$ variables};
\node[box,below=12mm of D] (Q) {$2t{+}1$ queries $R$, $R\wedge[u_i{=}b]$\\on $t$ variables,
  length $\le Q_*$};
\node[hw,left=of Q,fill=black!8] (S) {hardwired SAT circuit\\for length $Q_*$, $t$ variables};
\node[box,left=of S] (A) {accept iff\\$|\Sol(D)\cap K_j|=1$};
\node[hw,above=5mm of H] (C) {other sources and $\rho$, fixed};
\node[hw,below=6mm of Q] (K) {points of $K_j$, fixed};
\draw[arr] (E)--(H); \draw[arr] (C)--(H); \draw[arr] (H)--(I);
\draw[arr] (I)--(D); \draw[arr] (D)--(Q); \draw[arr] (Q)--(S);
\draw[arr] (S)--(A);
\draw[arr] (K)--(Q);
\node[draw,dotted,thick,rounded corners=4pt,inner sep=7pt,
      fit=(E)(C)(D)(Q)(S)(A)(K)] (frame) {};
\node[font=\small,anchor=south west] at (frame.north west)
  {one hybrid step: a circuit of size $S_*$ in the source $E$};
\end{tikzpicture}
\caption{The distinguisher in Theorem~\ref{thm:substitution}. The
isolator only ever receives the parent $H$, whose length is polynomial in
$\ell$, $v$, and $t$. The smaller SAT circuit sits outside $\I$ and reads
the $2t+1$ queries built from its output. The query-length cap $Q_*=Q(\ell+v+t+2)$ therefore
does not depend on the size of that circuit, so $\CS(\cdot,t)$ enters the
budget $S_*$ only linearly, as in \eqref{eq:test-budget}. Minimax turns $S_*$ into a separator, and
Valiant--Vazirani hashing turns the separator into a SAT circuit at the
next larger witness length.}
\label{fig:distinguisher}
\end{figure}

\subsection{Related work and open problems}\label{sec:related}

Beyond the $2/3$ threshold and the black-box bound, Dell et
al.~\cite{DKMW} treat related notions such as parity isolation, where the
output must keep an odd number of solutions. Our hypotheses concern unique
isolation only. The minimax step is a standard use of von Neumann's
theorem~\cite{vN} in the style of hard-core distribution
arguments~\cite{Imp}; we include its proof to make the dependence on the
distinguisher size explicit.

\paragraph{Explicit filters versus arbitrary outputs.}
The companion paper~\cite{BD26b} restricts the output: the isolator must
return the input conjoined with an explicit system of affine equations,
still chosen after reading the whole input. In that model it obtains
$\NP\subseteq\Ppoly$ from success $\Omega(n^{-\delta})$ for every fixed
$\delta<1$, and $2^{o(v)}$-size SAT circuits from success
$\omega(\log n/n)$. Our results apply to that model too,
but there its bounds are stronger. The difference is the private-region
test: for an explicit filter, counting retained points of an affine region
is a rank computation, while for an arbitrary output it is a satisfiability
problem. Paying for it with smaller SAT circuits is the role of
Lemma~\ref{lem:region} and the recursion, at the price of arity $tv$ and
threshold $2/(t+1)$. The point here is that the collapse below
inverse-logarithmic success does not need explicit outputs.

\paragraph{Open problems.}
The main open problem is the affine range between $\Omega(1/n)$ and
$\omega(n^{-1/2})$ for arbitrary outputs. The recurrence needs the parent
instance on $tv$ variables and the threshold $2/(t+1)$. For $p(n)=g(n)/n$,
this asks for $g(tv)$ larger than about $2v$, which a slowly growing $g$
violates whenever $t<v$. The pool construction of
Theorem~\ref{thm:general} has the right arity but needs a guarantee on
non-affine parents, and Section~\ref{sec:scope} explains why typical pools
cannot be made affine. A related question is whether the gap to the
explicit-filter bounds of~\cite{BD26b} can be closed by a cheaper region
test. Two smaller questions are the two-point excess between $n^{-c}$ and
$2^{-n}$, and the description-length guarantee $c/\log^aL$ for $a>1$.

\paragraph{Organization.}
Section~\ref{sec:method} sets up the minimax method, Section~\ref{sec:pools}
proves Theorems~\ref{thm:general} and~\ref{thm:twopoint}, and
Sections~\ref{sec:transfer} and~\ref{sec:recurrence} prove
Theorem~\ref{thm:main}. Section~\ref{sec:graded} proves
Theorem~\ref{thm:graded}, and Section~\ref{sec:scope} discusses the limits
of the method.

\section{Preliminaries}\label{sec:prelim}

All logarithms are base two. Fix an explicit bounded-fan-in Boolean-circuit
encoding. A description of length $L$ declares at most $L$ ordered input
variables, called witness inputs. Substituting constants and padding with
ignored description text do not introduce free variables.

\begin{definition}[Pruning and witness-length guarantee]\label{def:guarantee}
A pruning transformation $\I$ is a randomized, possibly nonuniform family
of circuits that maps a description $H$ and a random tape $\rho$ to a
circuit $\I(H;\rho)$ on the same ordered variables, with
\[
 \Sol(\I(H;\rho))\subseteq\Sol(H)\quad\text{for every $H$ and $\rho$.}
\]
Its size, advice, random-tape length, and output-description length are
bounded by fixed polynomials in the description length $L$. It has
witness-length guarantee $p$ if
\begin{equation}\label{eq:universal}
 \Pr_\rho\bigl[|\Sol(\I(H;\rho))|=1\bigr]\ge p(n)
\end{equation}
for all sufficiently large $n$ and every description $H$ with $n$ declared
variables, of any length, whose solution set is a nonempty affine subspace
of $\F_2^n$. No basis of the subspace is supplied, and on failure the
output may retain an arbitrary subset.
\end{definition}

Let $\CS(s,v)$ be the minimum size of a deterministic circuit that decides
satisfiability of every well-formed description of length at most $s$
with at most $v$ witness inputs. Inputs use a fixed padded encoding that
records the actual length; malformed inputs and descriptions over the cap
are rejected. Changes of encoding affect only fixed polynomial factors. We
assume $1\le v\le s$. Exhaustive search gives
\begin{equation}\label{eq:brute}
 \CS(s,v)\le2^v(s+v+2)^{O(1)}.
\end{equation}

\section{The minimax method}\label{sec:method}

\begin{lemma}[Two-distribution minimax]\label{lem:minimax}
Let $Y,N\subseteq\{0,1\}^\ell$ be disjoint and nonempty, let $S$ be a gate
budget, and let $0<\epsilon\le1$. Either there are distributions $\mu_Y$ on
$Y$ and $\mu_N$ on $N$ such that every deterministic circuit $C$ of size at
most $S$ satisfies
\begin{equation}\label{eq:hard}
 \bigl|\Pr_{\mu_Y}[C=1]-\Pr_{\mu_N}[C=1]\bigr|\le\epsilon,
\end{equation}
or there is a circuit of size
$O\bigl(M(S+\log(M+2)+1)\bigr)$, with $M=\ceil{32(\ell+2)\epsilon^{-2}}$,
that accepts every input in $Y$ and rejects every input in $N$.
\end{lemma}
\begin{proof}
Consider the finite zero-sum game whose rows are size-$S$ circuits and
their complements, whose columns are pairs $(y,z)\in Y\times N$, and whose
payoff is $C(y)-C(z)$. A mixed column strategy matters only through its two
marginals. If no pair $(\mu_Y,\mu_N)$ satisfies \eqref{eq:hard}, the
minimax theorem~\cite{vN} gives a distribution on signed tests whose
expected payoff exceeds $\epsilon$ against every pair $(y,z)$. Sample $M$
tests from it. By Hoeffding's inequality and a union bound over at most
$2^\ell$ inputs, some fixed list approximates every expectation within
$\epsilon/4$. A hardwired integer threshold on the sum of the list then
separates $Y$ from $N$. Each negation costs one gate. Neither distribution
needs to be samplable.
\end{proof}

All three transfers in this paper use the next lemma in the same way. In
each, $Y$ and $N$ are the uniquely satisfiable and the unsatisfiable
descriptions of length at most $\ell$, normalized to exactly $v$ declared
variables by conjoining constraints $[x_i=0]$ on the extra coordinates,
which adds $O(v)$ to the length; the polynomial length bounds below absorb
this. If either class is empty a constant
circuit separates them, so we assume both are nonempty.

\begin{lemma}[Hybrid lemma]\label{lem:hybrid}
Let $\mu_Y,\mu_N$ satisfy \eqref{eq:hard} at budget $S$ and parameter
$\epsilon$, and write $w(E)$ for the witness of $E\in Y$.
\begin{enumerate}[label=(\alph*)]
\item If $S$ is at least the cost of evaluating a description of length
 $\ell$ at a fixed point, then $\Pr_{\mu_Y}[w(E)=x]\le\epsilon$ for every
 $x$. In particular, $m$ independent draws from $\mu_Y$ have pairwise
 distinct witnesses except with probability at most $\binom m2\epsilon$.
\item Consider an experiment that draws private data $\pi$ from an
 arbitrary distribution, where $\pi$ determines a set
 $I(\pi)\subseteq[m]$ of \emph{inactive} positions; draws
 $E_i\sim\mu_N$ for $i\in I(\pi)$ and $E_i\sim\mu_Y$ for $i\notin I(\pi)$,
 independently; draws a tape $\rho$; and outputs a bit
 $Z=f(\pi,\rho,E_1,\ldots,E_m)$. Let $Z'$ be the output of the same
 experiment with every $E_i$ drawn from $\mu_Y$. Suppose that for every
 $\pi$, $\rho$, every $i\in I(\pi)$, and every fixing of the sources other
 than $E_i$, the map $E_i\mapsto f$ is computed by a circuit of size at
 most $S$. Then
 \[
  |\E Z-\E Z'|\le\epsilon\cdot\max_\pi|I(\pi)|.
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The circuit $E\mapsto E(x)$ rejects every source in $N$, so by
\eqref{eq:hard} it accepts $\mu_Y$ with probability at most $\epsilon$; a
union bound over pairs gives the second claim.

(b) Fix $\pi$ and $\rho$, list $I(\pi)$ in order, and let the $k$th hybrid
draw the first $k$ inactive sources from $\mu_Y$ instead of $\mu_N$. Two
consecutive hybrids differ only in the distribution of one inactive
source $E_i$. Fixing all other sources, the restriction $E_i\mapsto f$ is
a circuit of size at most $S$, so its acceptance changes by at most
$\epsilon$. Averaging over the fixed values, over $\rho$, and over $\pi$
gives the bound. No sampler for $\mu_Y$ or $\mu_N$ is needed, since every
fixed restriction satisfies \eqref{eq:hard} separately.
\end{proof}

In every application, $f$ evaluates the isolator's output on a private set
of points determined by the witnesses of active sources. Fixing the other
sources hardwires these points, and the hypothesis of (b) holds because
$f$ never needs the witness of an inactive source.

Finally, a separator for the promise problem gives a SAT circuit with the
same witness length.

\begin{lemma}[Witness-preserving promise transfer]\label{lem:VV}
There is a polynomial $P_0$ such that the following holds. If a circuit of
size $T$ separates uniquely satisfiable from unsatisfiable descriptions of
length at most $\ell=P_0(s+v+2)$ with at most $v$ variables, then
$\CS(s,v)\le\poly(s,v)(T+1)$.
\end{lemma}
\begin{proof}
Normalize to $v$ declared variables as above, and apply the
affine-hash construction of Valiant and Vazirani~\cite{VV}. For a uniform
$(v+1)$-row affine hash, some prefix of rows leaves exactly one witness
with probability at least $3/16$: for the right prefix, the number of
survivors $Z$ has mean $\mu\in(1/4,1/2]$ and $\E[Z(Z-1)]\le\mu^2$, so
$\Pr[Z=1]\ge\mu-\mu^2\ge3/16$.

Take polynomially many independent hash seeds and all prefixes of each. A union bound over all
descriptions of length at most $s$ fixes one list that gives a
uniquely satisfiable restriction of every satisfiable source. Every
restriction of an unsatisfiable source is unsatisfiable. All $v$ variables
stay declared and the hash constraints are gates. Pad the restrictions to
one common length and take the OR of the separator's answers. Answers on
restrictions with several solutions cannot cause an error in either
direction. The lists, queries, and copies have the stated size.
\end{proof}

\section{Pool parents}\label{sec:pools}

The simplest parent is a pool: for sources
$E_1,\ldots,E_M$ on shared variables, let
\[
 H(x)=\bigvee_{i=1}^ME_i(x),\qquad x\in\F_2^v,
\]
with the descriptions sorted into a fixed layout and padded to a common
length polynomial in $M$ and $\ell$. A private set $A\subseteq[M]$ of
active positions gets sources from $\mu_Y$ and the rest from $\mu_N$, so
the description of $H$ does not record $A$. The experiment runs $\I$ once
on $H$ and outputs $Z=1$ if exactly one point of
$W_A=\{w(E_i):i\in A\}$ satisfies the output. Fixing all sources but one
inactive $E_i$ hardwires $W_A$, so the restriction is a circuit of size
$\poly(M,\ell,v)$, and Lemma~\ref{lem:hybrid}(b) applies at such a budget.
In the mixed experiment $\Sol(H)=W_A$, so $Z=1$ whenever the output is
uniquely satisfiable.

\subsection{The harmonic pool and unrestricted inputs}\label{sec:general}

\begin{lemma}[Harmonic equalizer]\label{lem:harmonic}
For $M\ge1$, draw a nonempty set $A\subseteq[M]$ by choosing its size $k$
with probability $1/(kH_M)$ and then a uniform $k$-subset. For every
nonempty $T\subseteq[M]$,
\[
 \Pr\bigl[|A\cap T|=1\bigr]=\frac1{H_M}.
\]
\end{lemma}
\begin{proof}
Let $a=|T|$. For a uniform $k$-subset, the probability of meeting $T$ in
exactly one element is $a\binom{M-a}{k-1}/\binom Mk$. Using
$k\binom Mk=M\binom{M-1}{k-1}$, then
$\binom{M-a}{k-1}/\binom{M-1}{k-1}=\binom{M-k}{a-1}/\binom{M-1}{a-1}$, and
finally $M\binom{M-1}{a-1}=a\binom Ma$,
\[
 \frac1k\cdot\frac{a\binom{M-a}{k-1}}{\binom Mk}
 =\frac{\binom{M-k}{a-1}}{\binom Ma}.
\]
Summing over $k$ and using $\sum_{k=1}^M\binom{M-k}{a-1}=\binom Ma$ gives
$\sum_k\frac1k\Pr[|A\cap T|=1\mid|A|=k]=1$. Dividing by $H_M$ proves the
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Fix $\ell\ge v$ with $v$ large, and $M,\Delta$ with
$p(v)\ge1/H_M+\Delta$. Let $\epsilon=\Delta/(2M^2)$, and suppose
$\mu_Y,\mu_N$ satisfy \eqref{eq:hard} at a budget $\poly(M,\ell,v)$
covering the pool test. Draw $A$ as in Lemma~\ref{lem:harmonic}.

The mixed parent is satisfiable but need not be affine, so the general
guarantee gives $\E Z\ge p(v)$, collisions included.
Lemma~\ref{lem:hybrid}(b), with fewer than $M$ inactive sources, gives
$\E Z'\ge\E Z-M\epsilon$. In the reference experiment the description is
independent of $A$, and the witnesses are distinct except with probability
$\binom M2\epsilon$. Outside this event, fix the sources and $\rho$, and
let $T\subseteq[M]$ index the retained witnesses. By
Lemma~\ref{lem:harmonic}, $\Pr_A[Z'=1]$ is $1/H_M$ if $T\ne\emptyset$ and
zero otherwise. Hence $p(v)\le1/H_M+M^2\epsilon<1/H_M+\Delta$, a
contradiction. Lemma~\ref{lem:minimax} gives a separator of size
$\poly(\ell,M,\Delta^{-1})$, and Lemma~\ref{lem:VV} gives the stated bound
on $\CS(s,v)$.

For the consequence, take $M=\ceil{e^{2/p(v)}}$ and $\Delta=p(v)/2$. Since
$H_M\ge\ln(M+1)>2/p(v)$, the premise holds, and
$(s+M+\Delta^{-1})^D\le(s+2)^{O(1)}2^{O(1/p(v))}$. For $p(n)=g(n)/n$ this
is $(s+2)^{O(1)}2^{O(v/g(v))}$. If $p(n)\ge c/\log(n+2)$, then $M$ is
polynomial in $v$, so with sources normalized to $v=s$ variables every
parent has length at most $v^{c_0}$ for a constant $c_0$ depending only on
$c$ and the encoding.
\end{proof}

\subsection{A sharp threshold on two-point inputs}\label{sec:twopoint}

\begin{proof}[Proof of Theorem~\ref{thm:twopoint}]
\emph{Achievability.} Let $a\in\F_2^n$ and $b\in\F_2$ be uniform and output
$H\wedge[\langle a,x\rangle=b]$. A single solution survives with
probability $1/2$ because $b$ is uniform. For two distinct solutions $x,y$,
the values $\langle a,x\rangle$ and $\langle a,y\rangle$ differ with
probability $1/2$. When they differ exactly one solution survives for
either value of $b$, and when they agree both or neither survive. So the
success probability is exactly $1/2$ in both cases. The converse is the
same as in Theorem~\ref{thm:main}.

\emph{Forward direction.} Fix $\ell\ge v$ with $v$ large, and put
$\gamma=\gamma(v)$. Choose an even $M$ with $1/(2(M-1))\le\gamma/4$, so
$M=O(\gamma^{-1})$, and let $\epsilon=\gamma/(4M^2)$. Suppose
$\mu_Y,\mu_N$ satisfy \eqref{eq:hard} at a budget $\poly(M,\ell,v)$
covering the pool test. Take $A$ to be a uniform two-element subset of
$[M]$.

By Lemma~\ref{lem:hybrid}(a) the two active witnesses differ with
probability at least $1-\epsilon$, and then $H$ has exactly two solutions,
so $\E Z\ge(1/2+\gamma)(1-\epsilon)\ge1/2+\gamma-\epsilon$. Nothing is
assumed about $\I$ on the collision event. Lemma~\ref{lem:hybrid}(b), with
$M-2$ inactive sources, gives $\E Z'\ge\E Z-(M-2)\epsilon$.

In the reference experiment all $M$ sources are independent draws from
$\mu_Y$, so the description is independent of $A$, and the witnesses are
distinct except with probability $\binom M2\epsilon$. Fix the sources and
$\rho$ outside this event, and let $R$ be the number of the $M$ witnesses
retained by the output. Since $A$ is a uniform pair,
\[
 \Pr_A[Z'=1]=\frac{2R(M-R)}{M(M-1)}\le\frac12+\frac1{2(M-1)}.
\]
This parent has $M$ solutions and need not be affine, but no guarantee
about $\I$ is used on it. Combining the three bounds,
$\gamma\le1/(2(M-1))+M^2\epsilon\le\gamma/2$, a contradiction.
Lemma~\ref{lem:minimax} gives a separator of size
$\poly(\ell,M,\epsilon^{-1})=\poly(\ell,v)$, using $\gamma\ge(v+2)^{-c}$.
Taking $\ell=P_0(s+v+2)$, Lemma~\ref{lem:VV} gives $\CS(s,v)\le\poly(s,v)$
for all large $v$, and smaller $v$ are handled by \eqref{eq:brute}. Every
parent has $v$ variables and length $\poly(M,\ell)$; with sources
normalized to $v=s$ variables this is at most $v^{c_0}$ for a constant
$c_0$ depending only on $c$ and the encoding, so the guarantee is used only
on such inputs.
\end{proof}

\section{Product parents and a SAT-based checker}\label{sec:transfer}

For affine inputs we use product parents. Their private region can have
$2^t$ points, and the first lemma tests it using satisfiability on $t$
variables.

\begin{lemma}[Region test by SAT]\label{lem:region}
Consider $t$ blocks of width $v$, and in each block a list of one or two
explicitly known points. Let $K$ be the product of these sets. Given a
circuit $D$ on the $tv$ variables, whether $|\Sol(D)\cap K|=1$ is
determined by the answers to $2t+1$ nonadaptive satisfiability queries.
Each query has exactly $t$ declared variables and length polynomial in
$|D|$, $v$, and $t$, with a fixed exponent, and is computed from $D$ and the
listed points without enumerating $K$. If a circuit of size $T$ decides
satisfiability on all the queries, the test has size
$\poly(|D|,v,t)(T+1)$.
\end{lemma}
\begin{proof}
Merge equal points within a block, and let $r\le t$ be the number of blocks
with two distinct points. One bit selects between the two points in each
such block, and the other blocks are constant. This is an affine bijection
$\Phi:\F_2^r\to K$. Let
\[
 R(u)=D\bigl(\Phi(u_1,\ldots,u_r)\bigr)\wedge
        \bigwedge_{i=r+1}^{t}[u_i=0],
\]
with intermediate values computed by gates, so that
$|\Sol(R)|=|\Sol(D)\cap K|$. Query $R$ and, for each $i\le t$ and
$b\in\{0,1\}$, the circuit $R\wedge[u_i=b]$ on the same $t$ variables.
Two distinct solutions of $R$ differ in some coordinate $i$, and then both
$R\wedge[u_i=0]$ and $R\wedge[u_i=1]$ are satisfiable. Hence
$|\Sol(R)|=1$ exactly when $R$ is satisfiable and, for every $i$, at least
one of $R\wedge[u_i=0]$ and $R\wedge[u_i=1]$ is unsatisfiable. The test
evaluates this formula on the $2t+1$ answers. It needs an exact SAT
decider on every query, not a decider for the unique-solution promise
problem.
\end{proof}

\begin{lemma}[Flag lemma]\label{lem:flag}
Let $T\subseteq\{0,1\}^t$ and let $z$ be uniform in $\{0,1\}^t$. For
$0\le j\le t$ let $F_j=\{x:x_i=z_i\text{ for all }i>j\}$. Then
\[
 \sum_{j=0}^t\Pr\bigl[|T\cap F_j|=1\bigr]<2.
\]
\end{lemma}
\begin{proof}
The sets $F_t\supseteq F_{t-1}\supseteq\cdots\supseteq F_0$ shrink as $j$
decreases. Let $j_0$ be the largest $j$ with $|T\cap F_j|=1$, if any, and
let $\{x\}=T\cap F_{j_0}$. For $j<j_0$, $T\cap F_j\subseteq\{x\}$, and it
equals $\{x\}$ exactly when $x_i=z_i$ for all $j<i\le j_0$. The event
$j_0=j$ and the point $x$ depend only on the coordinates of $z$ above $j$,
so the coordinates $z_{j_0},z_{j_0-1},\ldots$ are fresh fair bits given
them. The number of levels with a singleton is therefore at most
$\sum_{r=0}^{t}2^{-r}=2-2^{-t}<2$ in expectation.
\end{proof}

\begin{theorem}[Transfer with a SAT-based checker]\label{thm:substitution}
Fix a pruning transformation $\I$ with witness-length guarantee $p$. There
are fixed polynomials $P,Q$ such that the following holds for all
$1\le v\le\ell$, $t\ge2$ with $tv$ large enough for the guarantee, and
$0<\Delta\le1$. If
\begin{equation}\label{eq:gap-premise}
 p(tv)\ge\frac2{t+1}+\Delta,
\end{equation}
then there is a deterministic circuit of size at most
\begin{equation}\label{eq:promise-rec}
 P(\ell+v+t+\Delta^{-1}+2)\Bigl[1+\CS\bigl(Q(\ell+v+t+2),t\bigr)\Bigr]
\end{equation}
that, on descriptions of length at most $\ell$ with at most $v$ variables,
accepts those with exactly one solution and rejects those with none. The
degrees of $P$ and $Q$ depend only on $\I$ and the encoding, not on $t$ or
on the SAT circuits used.
\end{theorem}
\begin{proof}
Let $\epsilon=\Delta/(4t)$, and suppose $\mu_Y,\mu_N$ satisfy
\eqref{eq:hard} at a budget $S_*$ fixed below. We derive a contradiction,
so Lemma~\ref{lem:minimax} gives a separator.

\paragraph{The experiment.}
For each of $t$ blocks draw a base $B_i\sim\mu_Y$. Choose a cutoff $j$
uniformly from $\{0,\ldots,t\}$, and draw partners $C_i\sim\mu_Y$ for
$i\le j$ and $C_i\sim\mu_N$ for $i>j$; the inactive sources are the
partners with $i>j$. Form
\begin{equation}\label{eq:parent}
 H(x_1,\ldots,x_t)=\bigwedge_{i=1}^t\bigl(B_i(x_i)\vee C_i(x_i)\bigr),
\end{equation}
sorting the two descriptions within each pair before placing them in a
fixed layout, and padding to a common length polynomial in $\ell$, $v$,
and $t$. The description of $H$ records neither which member of a pair is
the base nor the cutoff. Write $b_i=w(B_i)$ and, for $i\le j$,
$c_i=w(C_i)$, and let
\[
 K_j=\prod_{i\le j}\{b_i,c_i\}\times\prod_{i>j}\{b_i\}.
\]
The experiment runs $\I$ once on $H$ and outputs $Z=1$ if
$|\Sol(\I(H;\rho))\cap K_j|=1$.

\paragraph{Mixed acceptance.}
Here $\Sol(H)=K_j$, a product of one- and two-point sets, hence a nonempty
affine subspace in $tv$ variables. Since $\Sol(\I(H;\rho))\subseteq K_j$,
$Z=1$ exactly when the output is uniquely satisfiable, so $\E Z\ge p(tv)$.

\paragraph{Cost of the test.}
Fix everything except one inactive partner $C_i$. The region $K_j$ uses
$b_i$ in block $i$, not the witness of $C_i$, so its points are
hardwired. The test forms \eqref{eq:parent}, runs $\I$, and applies
Lemma~\ref{lem:region}. Each query has $t$ variables and length at most
$Q(\ell+v+t+2)$ for a fixed polynomial $Q$, which does not involve the SAT
circuit that answers the queries. Hardwiring an optimal SAT circuit for
that cap gives size
\begin{equation}\label{eq:test-budget}
 S_*\le\poly(\ell,v,t)\Bigl[1+\CS\bigl(Q(\ell+v+t+2),t\bigr)\Bigr],
\end{equation}
including the fixed context and the advice of $\I$. This also covers
evaluating a source at a point. By Lemma~\ref{lem:hybrid}(b), with at most
$t$ inactive sources, the reference acceptance satisfies
$\E Z'\ge p(tv)-t\epsilon$.

\paragraph{Reference acceptance.}
Now every source is drawn from $\mu_Y$, so the distribution of the pairs no
longer depends on $j$. By Lemma~\ref{lem:hybrid}(a), the two witnesses in
every block differ except with probability $t\epsilon$. Condition on the
unordered pairs and on $\rho$, outside this event. Which member of each
pair is the base is then an independent fair bit, and the sorted
description of $H$ does not depend on these bits. Identify each point of
$\prod_i\{b_i,c_i\}$ with its choice vector in $\{0,1\}^t$, let $T$ be the
set of retained choice vectors, and let $z$ be the vector of base choices.
Then $K_j$ is the set $F_j$ of Lemma~\ref{lem:flag}, and averaging over
$j$ gives $\E Z'\le2/(t+1)+t\epsilon$.

\paragraph{Conclusion.}
Combining, $p(tv)\le2/(t+1)+2t\epsilon=2/(t+1)+\Delta/2$, which
contradicts \eqref{eq:gap-premise}. The separator of
Lemma~\ref{lem:minimax} at budget $S_*$ has a repetition factor polynomial
in $\ell$, $t$, and $\Delta^{-1}$, which gives \eqref{eq:promise-rec}.
\end{proof}

\section{The recurrence and polynomial-size circuits}\label{sec:recurrence}

\begin{corollary}[Recurrence]\label{cor:normalized}
There are integers $A\ge1$ and $B\ge2$, depending only on $\I$ and the
encoding, such that for every fixed $\zeta>0$ the following holds for all
sufficiently large $v$. If $2\le t\le v$ and
\begin{equation}\label{eq:normalized-premise}
 p(tv)\ge\frac{2+\zeta}{t+1},
\end{equation}
then for every $s\ge v$,
\begin{equation}\label{eq:normalized}
 \CS(s,v)\le(s+2)^A\bigl[1+\CS\bigl((s+2)^B,t\bigr)\bigr].
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:substitution} with $\Delta=\min\{1,\zeta/(t+1)\}$
at the length $\ell=P_0(s+v+2)$ of Lemma~\ref{lem:VV}, and then
Lemma~\ref{lem:VV}. Since $t\le v\le s$, every argument of the resulting
polynomials is at most a $\zeta$-dependent constant times a fixed power of
$s+2$, and for large $s$ the constant is absorbed by one extra power.
\end{proof}

\begin{remark}[One step reaches inverse-logarithmic success]\label{rem:base}
One step with an exhaustive regional test suffices at this scale. If $p(n)\ge c/\log(n+2)$, take $t=\ceil{(8/c)\log(v+2)}$: then
$p(tv)\ge4/(t+1)$ and $2^t$ is polynomial, so $\NP\subseteq\Ppoly$. With
$t=\ceil{(2^{a+2}/c)\log^a(v+2)}$, success $c/\log^a(n+2)$ gives
quasipolynomial circuits. With sources normalized to $v=s$ variables, the
only parent has $tv\ge v$ variables and length at most $(tv)^{c_0}$, for a
constant $c_0$ fixed by the encoding and independent of the constant in
$t$. So a guarantee $c/\log L$ in description length, for any $c>0$, gives
$p\ge c/(2c_0\log(v+2))$ on that parent, and $t=\ceil{(8c_0/c)\log(v+2)}$
again gives $\NP\subseteq\Ppoly$. Below order $1/\log n$ the exhaustive
step costs $2^{\omega(\log n)}$, and the recursion is what removes it.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{(2) implies (1).} With polynomial-size SAT circuits, prefix
self-reduction finds a witness $w$ when one exists; outputting $H\wedge[x=w]$,
or the constant-zero circuit, isolates deterministically.

\emph{(1) implies (2).} For $0<a<1$ the guarantee for $a$ implies the one
for $a=1$ once $\log\log(n+4)\ge1$, so we may assume $a\ge1$. Put
$u=\log\log(v+4)$ and
\[
 t(v)=\ceil{2^{Ku^a}},\qquad K\ge C2^a+1.
\]
Since $u^a=o(\log v)$, we have $t(v)=v^{o(1)}$, so $2\le t<v$ for large
$v$. As $vt+4\le(v+4)^2$, we get $\log\log(vt+4)\le u+1$, and
$(u+1)^a\le2^au^a$ for $u\ge1$. Hence, for $u\ge2$,
\[
 (t+1)\,p(vt)\ge2^{Ku^a}\cdot2^{-C2^au^a}\ge2^{u^a}\ge4,
\]
which is \eqref{eq:normalized-premise} with $\zeta=2$. Let $v_1=t(v)$ and
$v_2=t(v_1)$. Since $\log\log(v_1+4)=O(\log u)$,
\[
 v_2=2^{O((\log\log\log(v+16))^a)}=o(\log(v+2)).
\]
For large $v$, both $v$ and $v_1$ exceed the threshold of
Corollary~\ref{cor:normalized}. Applying it at $v$ and then at $v_1$, and
finishing with exhaustive search \eqref{eq:brute} on $v_2$ variables,
gives
\[
 \CS(s,v)\le(s+2)^{O(B^2)}\,2^{v_2}=\poly(s)\qquad\text{for all }s\ge v.
\]
Small $v$ are handled by \eqref{eq:brute}, and taking $s,v$ polynomial in an
$\NP$ verifier's input length gives $\NP\subseteq\Ppoly$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polylog}]
Since $c\,(\log(n+4))^{a+1}/(\log(n+2))^a\to\infty$, we have
$c/(\log(n+2))^a\ge2^{-(a+1)\log\log(n+4)}$ for all large $n$. Apply
Theorem~\ref{thm:main} with exponent $1$ and $C=a+1$. The converse is the
same as in Theorem~\ref{thm:main}.
\end{proof}

\section{Graded consequences}\label{sec:graded}

The graded bounds iterate the recurrence along longer schedules, so we
first account for the growth of descriptions.

\begin{lemma}[Iterated accounting]\label{lem:iterate}
Fix $\zeta>0$. Let $v=v_0>v_1>\cdots>v_h$ be integers such that, for each
$i<h$, $v_i$ exceeds the threshold of Corollary~\ref{cor:normalized} and
\eqref{eq:normalized-premise} holds with $v=v_i$ and $t=v_{i+1}$. Then
\begin{equation}\label{eq:iterate}
 \CS(s,v)\le(s+2)^{O(B^h)}2^{v_h}
\end{equation}
for all $s\ge v$, with an implicit constant independent of $h$ and of the
sequence.
\end{lemma}
\begin{proof}
Let $s_0=s$ and $s_{i+1}=(s_i+2)^B$, and put $u_i=\log(s_i+2)$. Then
$u_{i+1}\le Bu_i+1$, so $u_i\le B^i(u_0+1/(B-1))\le2B^iu_0$. Step $i$
contributes $O(u_i)$ to the logarithm of the circuit size, for a total of
$O(B^h\log(s+2))$. The last level uses exhaustive search \eqref{eq:brute}
on $v_h$ variables, polynomial in $s_h$. The additive ones in
\eqref{eq:normalized} contribute $O(h)$ to the logarithm, which the same
bound absorbs.
\end{proof}

\subsection{Any fixed number of steps}

The proof of Theorem~\ref{thm:main} uses two steps. A fixed number of steps
reaches further, and the right scale is a fractional iterate of the
logarithm. Write $E_0(u)=u$ and $E_{m+1}(u)=2^{E_m(u)}$. Every $x\ge2$ is
uniquely $x=E_m(u)$ with $m\ge0$ and $2\le u<4$; put $A(x)=m+(u-2)/2$, a
continuous increasing coordinate with $A(\log x)=A(x)-1$ for $x\ge4$. For a fixed
integer $q\ge1$ and large $x$ let
\[
 R_q(x)=A^{-1}\bigl(A(x)-1/q\bigr),
\]
so $R_1=\log$, $R_q^{\circ q}=\log$, and $R_q(\log x)=\log R_q(x)$.

\begin{lemma}\label{lem:fractional}
For fixed $q\ge1$ and all large $x$: $R_q$ is increasing;
$R_q(Kx)\le KR_q(x)$ for $K\ge1$; $R_q(x^a)\le R_q(x)^a$ for $a\ge1$; and
$R_q(x)=x^{o(1)}$. For $q\ge2$, moreover, $R_q(x)/(\log x)^b\to\infty$
for every fixed $b$.
\end{lemma}
\begin{proof}
Put $d=2/q$ and $x=E_m(u)$. If $u\ge2+d$ then $R_q(x)=E_m(u-d)$, and the
elasticity $xR_q'(x)/R_q(x)$ is $E_{m-1}'(u-d)/E_{m-1}'(u)\le1$ by
convexity. If $u<2+d$ then $R_q(x)=E_{m-1}(u+2-d)$ and $x=E_{m-1}(2^u)$;
with $f=E_{m-2}$ the elasticity is
$f'(u+2-d)/(f'(2^u)\,2^u\ln2)\le1/(2^u\ln2)$, since $f'$ is nondecreasing
and $u+2-d\le2^u$. Hence $R_q(x)/x$ is
nonincreasing, which gives the second claim. The third follows from it and
commutation with $\log$: $\log R_q(x^a)=R_q(a\log x)\le aR_q(\log x)
=a\log R_q(x)$. For the fourth, $\log R_q(x)/\log x$ equals
$E_{m-1}(u-d)/E_{m-1}(u)$ in the first case and
$E_{m-2}(u+2-d)/E_{m-2}(2^u)$ in the second, where $2^u-(u+2-d)\ge d$; both
tend to $0$ uniformly as $m\to\infty$. Finally, for $q\ge2$,
$\log x=R_q^{\circ(q-1)}(R_q(x))=R_q(x)^{o(1)}$.
\end{proof}

\begin{theorem}\label{thm:fractional}
Fix an integer $q\ge1$ and $a,c>0$. A pruning transformation with
witness-length guarantee $p(n)\ge c/R_q(n)^a$ exists if and only if
$\NP\subseteq\Ppoly$. For $q\ge2$ this guarantee is eventually smaller
than $2^{-C(\log\log n)^b}$ for all fixed $b,C$.
\end{theorem}
\begin{proof}
The converse is as in Theorem~\ref{thm:main}. We may assume $a\ge1$. Put
$T(v)=\ceil{KR_q(v^2)^a}$ with $K\ge\max\{1,8/c\}$. Then $T(v)=v^{o(1)}$,
and since $vT(v)\le v^2$, $(T+1)p(vT)\ge8$, so
\eqref{eq:normalized-premise} holds with $\zeta=2$. By
Lemma~\ref{lem:fractional}, $T(v)\le DR_q(v)^{2a}$ with $D=K+1$, and by
induction $T^{\circ i}(v)\le D_i(R_q^{\circ i}(v))^{(2a)^i}$ for each fixed
$i$. At $i=q$ this is polylogarithmic in $v$, and one more step gives
$T^{\circ(q+1)}(v)\le C'R_q(\log v)^{(2a)^{q+1}}=(\log v)^{o(1)}$.
Lemma~\ref{lem:iterate} with $h=q+1$ gives
$\CS(s,v)\le(s+2)^{O(B^{q+1})}2^{(\log v)^{o(1)}}=\poly(s)$ for all large
$v$, and smaller $v$ are handled by \eqref{eq:brute}. For the
comparison, $\log R_2(n)=R_2(\log n)$ grows faster than every power of
$\log\log n$ by Lemma~\ref{lem:fractional}, and $R_q\ge R_2$ for $q\ge2$.
\end{proof}

\subsection{Quasi-polylogarithmic exponents}

\begin{proof}[Proof of Theorem~\ref{thm:graded}(i)]
Write $w=\log(v+2)$ and let $K=2C$. Put
\[
 t(v)=\ceil{2^{Kw^\epsilon+2}}.
\]
For large $v$ we have $2\le t<v$, so $vt+2\le(v+2)^2$ and
$\log(vt+2)\le2w$. Hence
$p(vt)\ge2^{-C2^\epsilon w^\epsilon}\ge2^{-Kw^\epsilon}$ and
$(t+1)p(vt)\ge4$, so \eqref{eq:normalized-premise} holds with $\zeta=2$.

Iterate $v_{i+1}=t(v_i)$ and let $w_i=\log(v_i+2)$. For $w_i\ge1$,
\[
 w_{i+1}\le Kw_i^\epsilon+4\le(K+4)w_i^\epsilon,
\]
so $y_i=\log w_i$ satisfies $y_{i+1}\le\epsilon y_i+c_0$ with
$c_0=\log(K+4)$, and therefore
$y_i\le\epsilon^iy_0+c_0/(1-\epsilon)$. Fix a terminal cap $V_0$ large
enough that every $v>V_0$ exceeds the threshold of
Corollary~\ref{cor:normalized} and satisfies the conditions above, and
also $V_0\ge2^{W_*}$ with $W_*=2^{c_0/(1-\epsilon)+1}$. Stop at the first
$h$ with $v_h\le V_0$. If $\epsilon^iy_0\le1$, then $w_i\le W_*$ and so
$v_i\le V_0$. Hence
\[
 h\le1+\frac{\log y_0}{\log(1/\epsilon)}
  =1+\frac{\log\log\log(v+2)}{\log(1/\epsilon)},
\]
and $B^h\le B\,(\log\log(v+2))^{\kappa}$ with
$\kappa=\log B/\log(1/\epsilon)$. Lemma~\ref{lem:iterate} gives
\[
 \CS(s,v)\le(s+2)^{O((\log\log(v+4))^\kappa)}\,2^{V_0}.
\]
For an $\NP$ language at input length $m$, take $s,v=\poly(m)$ to get
circuits of size $m^{(\log\log m)^{O(1)}}$.
\end{proof}

\subsection{Inverse-polynomial success below the square root}

\begin{proof}[Proof of Theorem~\ref{thm:graded}(ii)]
Let $\beta=\delta/(1-\delta)<1$ and $t(v)=\ceil{Kv^\beta}$ with $K$ large.
Then $t^{1-\delta}\ge K^{1-\delta}v^\delta$, so
\[
 t\,p(tv)\ge c\,t^{1-\delta}v^{-\delta}\ge cK^{1-\delta}>4,
\]
and the normalized recurrence applies with $\zeta=2$. With $u_i=\log v_i$
we have $u_{i+1}\le\beta u_i+C_1$ for a fixed $C_1$. Fix a terminal cap
$V_0$ as in the proof of part~(i), and stop at the first $h$ with
$v_h\le V_0$. This takes
\[
 h\le\frac{\log\log(v+2)}{\log(1/\beta)}+O(1)
\]
steps, so $B^h=O((\log(v+2))^\kappa)$ with
$\kappa=\log B/\log(1/\beta)$. By \eqref{eq:iterate}, with the constant
factor $2^{v_h}\le2^{V_0}$ absorbed,
\begin{equation}\label{eq:qp}
 \CS(s,v)\le(s+2)^{O((\log(v+2))^\kappa)}.
\end{equation}
This is quasipolynomial for $s=\poly(v)$, and composing with the
polynomial-size reduction from a fixed $\NP$ verifier gives the same bound
at the original input length.
\end{proof}

\subsection{The square-root boundary}

\begin{proof}[Proof of Theorem~\ref{thm:graded}(iii)]
Choose a rational $\theta$ with $(2/C)^2<\theta<1$ and let
$t(v)=\floor{\theta v}$. Since $C\sqrt\theta>2$, there is a fixed
$\zeta>0$ such that, for all large $v$,
\[
 (t+1)p(tv)\ge\frac{C(t+1)}{\sqrt{tv}}>2+\zeta.
\]
After $h$ steps the witness cap is at most $\theta^hv$, and exhaustive
search finishes, so
\begin{equation}\label{eq:linear-shrink}
 \log\CS(s,v)=O\bigl(B^h\log(s+2)+\theta^hv\bigr).
\end{equation}
With $u=\log(s+2)$ and $v>u$, take $h=\floor{\log_{B/\theta}(v/u)}$. Both
terms are then $O(v^\alpha u^{1-\alpha})$ with
\[
 \alpha=\frac{\log B}{\log(B/\theta)}<1.
\]
If the recursion reaches the fixed terminal cap earlier, solve directly;
this changes the bound by at most a fixed polynomial factor. For
$s\le\poly(v)$ we have $u=O(\log(v+2))$, which gives the stated bound. The
exponent
$\alpha$ depends on the isolator and on $C$.
\end{proof}

\subsection{Super-square-root success}

\begin{proof}[Proof of Theorem~\ref{thm:graded}(iv)]
Let $g(n)=\sqrt n\,p(n)$, so $g\to\infty$. Define
\[
 G(v)=\min\Bigl\{v^{1/4},\ \inf_{n\ge v}g(n)\Bigr\},\qquad
 t(v)=\ceil{v/G(v)}.
\]
Then $G(v)\to\infty$, and for large $v$ we have $2\le t(v)<v$. Since
$t(v)v\ge v$ and $t(v)/v\ge1/G(v)$,
\[
 t(v)\,p\bigl(t(v)v\bigr)=g\bigl(t(v)v\bigr)\sqrt{t(v)/v}
 \ge\sqrt{G(v)}>4,
\]
so the recurrence applies with $\zeta=2$. For every fixed $J$, all large
witness caps satisfy $t(v)\le v/2^J$. Above the $J$-dependent threshold
there are therefore at most $(\log v)/J$ steps, and below it a bounded
number, so the total number of steps to a fixed terminal cap is
$o(\log v)$. Thus $B^h=v^{o(1)}$, and \eqref{eq:iterate}, with the
constant terminal factor $2^{v_h}$ absorbed, gives
$\CS(s,v)\le(s+2)^{v^{o(1)}}$, which is $2^{v^{o(1)}}$ for $s=\poly(v)$.
The schedule values can be hardwired with $O((\log v)^2)$ bits, and no
computability or monotonicity of $p$ is assumed.
\end{proof}

\section{Scope and limitations}\label{sec:scope}

\begin{remark}[Exponentially small excess]\label{rem:exp-excess}
The excess $\gamma$ cannot be an arbitrary positive function. Let $N=2^n$.
Draw two independent uniform vectors in $\F_2^n$ and let $a$ be the first
nonzero one; if both are zero, output $H$ unchanged. Otherwise output
$H\wedge[\langle a,x\rangle=b]$ for a uniform bit $b$. Conditioned on not
falling back, $a$ is uniform among nonzero vectors. Then a single solution
survives with probability $1/2+1/(2N^2)$, and two distinct solutions are
separated with probability $(1-N^{-2})\cdot N/(2(N-1))=1/2+1/(2N)$. The
excess $2^{-n-1}$ is thus achievable unconditionally.
\end{remark}

\paragraph{Few survivors are enough.}
\begin{proposition}[Bounded ambiguity]\label{prop:ambiguity}
Suppose a pruning transformation leaves between $1$ and $k(n)$ solutions
with probability at least $p(n)$ on some class of inputs, where $k$ is
known (possibly as advice). Conjoining its output with a random affine hash
gives a pruning transformation on the same class with success at least
$p(n)/(64\log(k(n)+1))$. Consequently:
\begin{enumerate}[label=(\alph*),nosep]
\item on affine inputs, constant success with $k(n)\le n^d$ for a fixed $d$
 implies $\NP\subseteq\Ppoly$;
\item on all inputs, $np(n)/\log(k(n)+1)\to\infty$ gives SAT circuits of
 size $2^{o(v)}$ for polynomial-length descriptions.
\end{enumerate}
\end{proposition}
\begin{proof}
Replace $k$ by $\min\{k,2^n\}$, which keeps the success event. Let
$m=\ceil{\log k}$ and $R=2^{\ceil{\log(m+2)}}<2(m+2)$. Choose $j$
uniformly in $\{0,\dots,R-1\}$ and a uniform affine map
$h:\F_2^n\to\F_2^j$, and output $D\wedge[h(x)=0]$, where $D$ is the
pruner's output. The hash does not look at $D$, so it does not matter that
$D$ need not be affine. Fix an output with $t=|\Sol(D)|\in[1,k]$. The scale
$j=\ceil{\log t}+1\le m+1$ is sampled with probability $1/R$, and there the
number of survivors $Y$ has mean $\lambda\in(1/4,1/2]$ and
$\E[Y(Y-1)]\le\lambda^2$ by pairwise independence, so
$\Pr[Y=1]\ge\lambda-\lambda^2\ge3/16$. Hence the success is at least
$3p/(16R)\ge p/(64\log(k+1))$. Part (a) follows from Remark~\ref{rem:base},
since the new success is $\Omega(1/\log n)$. Part (b) follows from
Theorem~\ref{thm:general} applied with $g(n)=np(n)/(64\log(k(n)+1))$.
\end{proof}

\paragraph{No oracle remains.}
Lemma~\ref{lem:region} calls a SAT circuit on fewer variables that is
already available, and its $2t+1$ calls are replaced by copies of that
circuit. Lemma~\ref{lem:minimax} then produces a new ordinary circuit. For
Theorem~\ref{thm:main} there are exactly two applications followed by
exhaustive search.

\paragraph{Witness length versus description length.}
Asking for the guarantee at every description length gives the isolator
nothing extra to overcome on long inputs, since its resources grow
polynomially with $L$. Several results call $\I$ only on inputs whose description length is
polynomial in their arity with a fixed exponent. After normalizing sources
to $v=s$ variables, every parent in Remark~\ref{rem:base}, in
Theorem~\ref{thm:twopoint}, and in Theorem~\ref{thm:general} with
$p(n)\ge c/\log n$ has $n\ge v$ variables and length at most $n^{c_0}$,
where $c_0$ depends only on the encoding and on $c$. These conclusions
therefore hold under a guarantee restricted to inputs with
$L\le n^{c_0}$:
\begin{itemize}[nosep]
\item affine success $c/\log n$ gives $\NP\subseteq\Ppoly$, and affine
 success $c/\log^an$ gives quasipolynomial-size circuits for $\NP$
 (Remark~\ref{rem:base});
\item two-point success $1/2+n^{-c}$ gives $\NP\subseteq\Ppoly$
 (Theorem~\ref{thm:twopoint});
\item general success $c/\log n$ gives $\NP\subseteq\Ppoly$
 (Theorem~\ref{thm:general}).
\end{itemize}
The recursion behind Theorems~\ref{thm:main} and~\ref{thm:graded} does use
the uniformity in $L$. For example, in the proof of Theorem~\ref{thm:main}
the second-level parent has $v^{o(1)}$ variables, in the original witness length $v$, but
descriptions of length polynomial in $v$, so the description is
superpolynomial in its own arity. The same happens in
Theorem~\ref{thm:general} below $c/\log n$, where the pool has
$2^{\Theta(1/p)}$ sources. For a guarantee $c/\log^aL$ with $a>1$, the
required cutoff at the second level does not shrink with the witness
length, because the isolator may pad its output to description length at
least $L$; the argument then gives only quasipolynomial circuits, as above. The
case $a=1$ holds for every $c>0$ by Remark~\ref{rem:base}; we do not know whether
$\NP\subseteq\Ppoly$ follows from $c/\log^aL$ for $a>1$.

\paragraph{Nonuniformity.}
The distributions $\mu_Y,\mu_N$, the fixed tests, the threshold circuit,
and the SAT circuits are nonuniform existence objects. A uniform isolator
does not yield uniform constructions of them, and all conclusions are
circuit upper bounds.

\paragraph{The inverse-linear range.}
The recursion removes the $2^t$ cost of the exhaustive regional test, but
it keeps the parent arity $tv$ and the threshold $2/(t+1)$. The threshold is
tight up to a constant. At the reference end every $K_j$ is an affine
subset of $\Sol(H)$, and $r$ uniformly random affine equations restrict to
uniformly random equations on it; with $r$ uniform in $\{0,\dots,t\}$,
the retained set meets each $K_j$ in exactly one point with probability at
least $\prod_{i\ge1}(1-2^{-i})/(t+1)>0.28/(t+1)$. So for this flag-based
transfer a contradiction requires $t=\Omega(1/p)$ blocks. Since the
next level works on $t$ variables, progress needs $t<v$, so $n=tv>t^2$ and
$p(n)\approx 4/t$ forces $p\gtrsim n^{-1/2}$. For
$p(n)=n^{-\delta}$ the contracting schedule has $t\approx v^{\delta/(1-\delta)}$,
which shrinks the witness length only for $\delta<1/2$, or at
$\delta=1/2$ with a coefficient above $2$. The pool of
Section~\ref{sec:general} keeps the arity at $v$ but needs a guarantee on
non-affine parents, and restricting attention to typical pools does not
help. If four sources are drawn independently from a distribution whose
witness atoms have probability at most $\eta$, their four witnesses form an
affine set only if two coincide or the four sum to zero, which together
have probability at most $7\eta$. A linear lift does not help either, since
linear images of affine sets are affine. Affine guarantees between
$\Omega(1/n)$ and $O(n^{-1/2})$ seem to need a nonlinear encoding or
correlated sources with a separately justified hybrid.

\section*{Acknowledgements}
We are grateful to Dieter van Melkebeek for his generosity with his time,
and for many helpful suggestions and discussions, which improved the
presentation and pointed to further directions for strengthening the
results. We also thank him for the paper with Dell, Kabanets, and
Watanabe~\cite{DKMW}, which raised the question studied here and started
this work.

\section*{AI methodology statement}
We used Claude (Anthropic) to assist with restructuring the manuscript and
drafting and revising its exposition; proposing simplifications of proofs,
including the nonadaptive region test of Lemma~\ref{lem:region} and the
separate statements of Lemmas~\ref{lem:hybrid} and~\ref{lem:flag}; checking
the harmonic identity of Lemma~\ref{lem:harmonic} and the region test
numerically on small cases; and locating related literature and drafting
the comparison with prior work. The tool materially affected
Sections~1, 3, 5, and~8. We also used ChatGPT (OpenAI) and an automated
reviewing tool to audit the proofs and calculations; the corrections they
identified, in the abstract, Figure~\ref{fig:distinguisher}, and
Sections~3, 7, and~8, were adopted after the author checked them. The
author verified the correctness and
originality of all content, including references.

\end{document}